\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Resampling separated bonds and site overlap in the two-dimensional Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, site overlap, link overlap, Gaussian Riesz transform, resampling}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\mathbb P}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Resampling separated bonds and site overlap\\in the two-dimensional Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25125134}}
\begin{document}
\maketitle
\begin{abstract}
How much can resampling one group of couplings change the response to resampling another? For the Gaussian Edwards--Anderson model on free squares, we give two sufficient conditions for the mean squared site overlap to vanish at a fixed positive temperature. Both use the sum of squared bond expectations. In a window of side proportional to $r$, we resample two sets at least $\lfloor\sqrt r\rfloor$ lattice spacings apart. Each additive term depending only on couplings in a region of smaller diameter cancels. It suffices that the spatial average of the first absolute moment of the mixed difference grow at most as $r\log r$ at all large dyadic scales, taking the volume limit superior at each scale. For two squares separated by a distance comparable to their side, we give a second test using a moment of any fixed order greater than one and at most two. The proofs combine a weak type estimate for the Gaussian Hessian with averages over separating cuts. The required estimates at low temperature remain open.
\end{abstract}

\section{What changes when two regions are resampled?}

Consider the nearest-neighbor graph of $\Lambda=[1,L]^2\cap\Z^2$ with free boundary. Let $V=L^2$. At each edge $e=xy$ put an independent standard normal variable $J_e$. At fixed $0<\beta<\infty$, write $X_e=\sigma_x\sigma_y$ and sample $\sigma\in\{-1,1\}^\Lambda$ with probability
\[
 \mu_J(\sigma)=Z(J)^{-1}\exp\Big(\beta\sum_e J_e X_e\Big).
\]
Brackets denote thermal expectation at fixed $J$. For two independent samples at the same $J$, put $R=V^{-1}\sum_x\sigma_x^1\sigma_x^2$. We ask when
\begin{equation}\label{goal}
 \E\av{R^2}=\frac1{V^2}\sum_{a,b\in\Lambda}\E\av{\sigma_a\sigma_b}^2
 \longrightarrow 0\qquad(L\to\infty).
\end{equation}

For an edge set $W$ consider the conditional mean of its unnormalized link overlap,
\[
 S_W=\sum_{e\in W}\av{X_e}^2=\Big\langle\sum_{e\in W}X_e^1 X_e^2\Big\rangle .
\]
For disjoint $I,K\subseteq W$, take one independent copy of the couplings. Write $J^I$ for replacement on $I$ from this copy, and likewise for $K$ and $I\cup K$. Define
\begin{equation}\label{four}
 D_{I,K}S_W=S_W(J)-S_W(J^I)-S_W(J^K)+S_W(J^{I\cup K}).
\end{equation}
The same replacements occur twice. A term depending on couplings off $K$ cancels, as does one depending on couplings off $I$. Even a large sum of such terms disappears.

A previous sufficient condition for~\eqref{goal} bounds the variance of the entire $S_W$ by order $r^2(\log r)^3$ on average for windows of side $3r$ along a sequence of widths \cite[Corollary~6]{Link}. It uses a spatial bound on squared thermal bond covariances \cite[Theorem~6]{Site}. The tests below allow the use of fewer moments and discard parts of the fluctuation. They differ in geometry and in which scales enter. We do not establish a strict separation of the conditions for this model.

\subsection{A first moment in one window}

Use sup distance throughout. Orient edges right and up, and assign each edge to its tail. For $r=2^j$, $j\ge0$, tile the plane by translates of $[1,r]^2\cap\Z^2$ by $r\Z^2$. Retain the tiles $B$ meeting $\Lambda$. Let $W_B$ consist of the edges of the graph with tails in the concentric square of side $7r$.

Use a second tiling of the plane in the same convention, of side $d=\lfloor\sqrt r\rfloor$. Mark each small tile independently with probability $1/2$, independently of all couplings. Inside $W_B$ take
\begin{itemize}
 \item $I_B$ to consist of edges assigned to marked tiles,
 \item $K_B$ to consist of edges assigned to unmarked tiles all eight of whose neighbors are unmarked.
\end{itemize}
The two sets have tail separation at least $d+1$. In particular a sum of functions each depending on couplings of tail diameter at most $d$ contributes zero to~\eqref{four}. Set
\begin{equation}\label{a}
 A_{j,L}=1+\frac{r^2}{V}\sum_B \frac{\E|D_{I_B,K_B}S_{W_B}|}{r},
 \qquad A_j=\limsup_{L\to\infty} A_{j,L}.
\end{equation}
The expectation includes the marks and replacements. The prefactor outside the sum is asymptotically the reciprocal tile count for fixed $j$.

\begin{theorem}\label{first}
If
\begin{equation}\label{div}
 \sum_{j\ge0}\frac{1}{A_j\log(2+A_j)}=\infty ,
\end{equation}
then~\eqref{goal} holds. In particular $A_j=O(1+j)$ suffices. So does a bounded $A_j$ along any unbounded sequence of indices.
\end{theorem}

A simpler sufficient input replaces the numerator in~\eqref{a} by $\E|S_{W_B}(J)-S_{W_B}(J^{W_B})|$. Indeed, center $S_{W_B}$ conditionally on all couplings outside $W_B$. The mixed difference is unchanged. Its first absolute moment is at most four times that of the centered variable, and conditional Jensen bounds the latter by the replacement cost. One may also subtract any sum of local functions as above before using this simpler test.

\subsection{Two separated squares}

Let $s=2^\ell$, $\ell\ge0$, and use the retained tiles of side $s$. Write $I_B$ in this subsection for \emph{all} edges assigned to tile $B$. Use ordered tile pairs $B,B'$ whose indices in $\Z^2$ have sup distance between 4 and 8 inclusive. With $I=I_B$ and $K=I_{B'}$, put, for fixed $1<p\le2$,
\begin{equation}\label{m}
 M_{\ell,L}=1+\left(\frac{s^2}{V}\sum_{B,B'}
 \frac{\E|D_{I,K}S_{I\cup K}|^p}{s^p}\right)^{1/p},
 \qquad M_\ell=\limsup_{L\to\infty}M_{\ell,L}.
\end{equation}
Here only the two squares are resampled. Their surroundings are common to all four evaluations.

\begin{theorem}\label{pair}
Let $\theta=1-1/p$ and $H_j=1+\sum_{\ell=0}^j 2^{-\theta(j-\ell)}M_\ell$. If
\begin{equation}\label{series}
 \sum_{j\ge0}H_j^{-1}=\infty ,
\end{equation}
then~\eqref{goal} holds. In particular $M_\ell=O((1+\ell)\log(2+\ell))$ suffices.
\end{theorem}

Both theorems hold along any sequence of volumes, using the same sequence in the hypotheses and conclusion. All logarithms are natural.

\begin{corollary}\label{outside}
For each tile $B$ of side $s$, let $U_B$ be the edges assigned to the concentric square of side $3s$. In both criteria of Theorem~\ref{pair} one can replace $M_\ell$ by
\[
 1+\limsup_{L\to\infty}\left(\frac{s^2}{V}\sum_B
 \frac{\E|S_{I_B}(J)-S_{I_B}(J^{U_B^c})|^p}{s^p}\right)^{1/p}.
\]
Thus one may hold a neighborhood of each square fixed and resample its exterior.
\end{corollary}

\begin{proof}
For $S_{I_B}$ subtract its conditional expectation given $J_{U_B}$. This leaves the mixed difference unchanged since $K$ misses $U_B$. Conditional Jensen bounds the residual norm by the exterior replacement norm. Use the triangle inequality for the four terms, repeat for the other square and use the bounded number of partners per tile.
\end{proof}

The key point of the first test is that a first moment need only give a tail bound on the matrix of covariances. We truncate the observables built from cuts after obtaining their correlation with a spin pair. In the second test, a cut observable cannot put much of its squared coefficient mass in a small square. This gives a summable factor across lengths as soon as $p>1$.

\section{From a mixed difference to a covariance block}

Let $C_{ef}=\Cov_{\mu_J}(X_e,X_f)$ and write $\|\cdot\|_{\HS}$ for the square root of the sum of squared entries. In this section the graph may be any finite simple graph with the same Gaussian law and no field. The sets are deterministic, or fixed by conditioning on independent choices. Constants denoted by $c$ can change from line to line and may depend on $\beta$ and on the fixed $p$.

\begin{lemma}\label{transfer}
For disjoint $I,K\subseteq W$ and $t>0$,
\begin{equation}\label{weak}
 \pr\{\|C_{I,K}\|_{\HS}>t\}
 \le \frac{2}{t}\left(\frac{\sqrt{|W|}}{\beta}+\E|D_{I,K}S_W|\right).
\end{equation}
For $1<p\le2$,
\begin{equation}\label{strong}
 \big\|\,\|C_{I,K}\|_{\HS}\,\big\|_{L^p}
 \le c\left(\sqrt{|W|}+\|D_{I,K}S_W\|_{L^p}\right).
\end{equation}
\end{lemma}

\begin{proof}
The empty block is immediate. Write $F=\log Z$ and let $P_I$ integrate out just the variables in $I$. Put $Q=(1-P_I)(1-P_K)$ and
\[
 N_W=\sum_{e\in W}(J_e\partial_e-\partial_e^2),
 \qquad U=\sum_{e\in W}J_e X_e .
\]
The projections commute with $N_W$, since integrated coordinates contribute zero by Gaussian integration by parts. The mixed $I,K$ block of the Hessian of $QF$ equals that of $F$, namely $\beta^2 C_{I,K}$. Differentiation gives
\[
 N_W F=\beta\av{U}-\beta^2(|W|-S_W).
\]

We recall the bound $\Var(U)\le|W|$ from \cite[Theorem~5]{Link}, under the joint law of the disorder and one sample. Indeed, conditional on that sample, the negative log density of $J$ has Hessian $\mathrm{Id}+\beta^2 C\ge\mathrm{Id}$. The Brascamp--Lieb variance inequality \cite[(1.3)]{BL} gives the bound conditionally since $U$ is then linear. The conditional law of $U$ is the same for every sample by the change $J_{xy}\mapsto J_{xy}\sigma_x\sigma_y$, which preserves $Z$ by a spin change of variables. This proves the bound also after averaging.

Thus $\|Q\av{U}\|_p\le\sqrt{|W|}$ for $1\le p\le2$, by orthogonal projection in $L^2$ after centering. Also $QS_W$ is the conditional mean of~\eqref{four} given $J$. We obtain
\begin{equation}\label{generator}
 \beta^{-2}\|N_W QF\|_p
 \le \beta^{-1}\sqrt{|W|}+\|D_{I,K}S_W\|_p .
\end{equation}

Now fix all variables outside $W$. For $g=N_W QF$, the Gaussian second-order Riesz transform $D_W^2 N_W^{-1}g$ is $D_W^2 QF$, since the inverse discards a constant in the $W$ variables. All these operations are in the square-integrable domain. Indeed $F$ has at most linear growth with bounded first and second derivatives, also after the indicated averages. The dimension-free weak type $(1,1)$ estimate of Chen, Chewi, Lu and Zhang \cite[Theorem~3.3, (29)]{CCLZ} bounds the conditional probability that the Hilbert--Schmidt norm exceeds $\beta^2 t$ by twice the conditional first absolute moment of $g$ divided by $\beta^2t$. Integrate and use~\eqref{generator} to get~\eqref{weak}. Their strong $L^p$ bound \cite[Lemma~3.2 and Corollary~3.5]{CCLZ} gives~\eqref{strong} by integration of the $p$th powers.
\end{proof}

\section{Observables on separating cuts}

We give the cut argument of \cite[Sections~2--3]{Site} in a form allowing truncation. Fix $m\ge0$ with $r_m=2^m\le L$ and put $r_j=2^j$ for $0\le j\le m$. Write $[\,\cdot\,]$ for expectation over $J$ and a uniform ordered pair of sites $a,b$, with the integrand multiplied by $\ind_{\{\|a-b\|_\infty>2r_m\}}$. Thus the total mass is at most one. The discarded mass is at most $c(r_m/L)^2$.

For a retained pair put $G=\sigma_a\sigma_b$, $u_e=\Cov_{\mu_J}(G,X_e)$. Let $S(k,a)$ consist of edges between sup radii $k-1$ and $k$ about $a$, restricted to the graph. For $1\le k\le 2r_m$, negating the couplings on this cut reverses the sign of $\av G$ by flipping the spins inside it. Consequently
\begin{equation}\label{one}
 \E|\av G|\le\sqrt{\pi/2}\,\beta\,\E\|u_{S(k,a)}\|_2 .
\end{equation}
Indeed, rotate the cut couplings $x$ into $-x$ along $x\cos t+y\sin t$, $0\le t\le\pi$, with $y$ an independent copy. The velocity is standard Gaussian independent of the current environment. The gradient on the cut is $\beta u_{S(k,a)}$. Integrating the expected absolute derivative and dividing by two gives~\eqref{one}.

Form an edge vector $z_j$ on the union $E_j(a)$ of the cuts $r_j\le k<2r_j$. On each cut it is $u_{S(k,a)}$ normalized to length $1/r_j$, or zero if that vector vanishes. Elsewhere it is zero. Set
\[
 W_j^* = z_j\cdot(X-\av X).
\]
The cuts are disjoint. At fixed disorder the coefficients are deterministic under $\mu_J$, so
\begin{equation}\label{obs}
 \|z_j\|_2^2\le 1/r_j,\qquad
 \av{W_i^* W_j^*}=z_i^\top C z_j,\qquad
 [|\av G|]\le c[\av{G W_j^*}]
\end{equation}
by averaging~\eqref{one} over $k$. For $i\le j$ and $a$ in a tile $B$ of side $r_j$, both vectors are supported in $W_B$. A fixed edge belongs to $E_i(a)$ for at most $c r_i^2$ centers $a$.

We will use a common summation argument. Suppose $Y_j$ are observables with
\begin{equation}\label{sum}
 [|\av G|]\le c[\av{G Y_j}]+\epsilon,\qquad
 [|\av{Y_i Y_j}|]\le c\,2^{-(j-i)/2}h_j\quad (i\le j)
\end{equation}
for deterministic $h_j>0$. Set $Z_*=\sum_{j=0}^m h_j^{-1}$ and $b_j=1/(Z_*h_j)$. Multiply the first inequality by $b_j$ and sum. Cauchy--Schwarz and the second inequality give
\[
 \left[\left\langle\Big(\sum_j b_j Y_j\Big)^2\right\rangle\right]
 \le \frac{2c}{Z_*}\sum_i b_i\sum_{j=i}^m 2^{-(j-i)/2}\le c/Z_* .
\]
Since $(\av G)^2\le|\av G|$, we conclude
\begin{equation}\label{end}
 \E\av{R^2}\le c(r_m/L)^2+\epsilon+c/\sqrt{Z_*}.
\end{equation}

For later use, let $T_B$ be any submatrix of $C$ on $W_B\times W_B$ with some entries set to zero, depending on $J$ and $B$ but independent of the choice of $a,b$ within the average. At fixed $J$, with $r=r_j$,
\begin{equation}\label{rows}
 \frac{1}{r^2}\sum_{a\in B\cap\Lambda}
 \frac{\|(T_B)_{E_i(a),W_B}\|_{\HS}}{\sqrt{r_i r}}
 \le c\sqrt{\frac{r_i}{r}}\,\frac{\|T_B\|_{\HS}}{r}.
\end{equation}
In fact the sum of the squared row-restricted norms is at most $c r_i^2\|T_B\|_{\HS}^2$ by the center count. Apply Cauchy--Schwarz. Each summand before averaging bounds $|z_i^\top T_B z_j|$ for any retained $b$. This convention handles partial tiles without changing the denominator.

\section{Proof of Theorem~\ref{first}}

Fix $j$, write $r=r_j$, and take a tile $B$ as in~\eqref{a}. On $W_B\times W_B$ let $T_B$ agree with $C$ on pairs of tails at distance at least $2d$ and vanish elsewhere. Put $X_B^*=\|T_B\|_{\HS}/r$. Neither $T_B$ nor $X_B^*$ depends on the marks. We first claim
\begin{equation}\label{tail}
 \frac{r^2}{V}\sum_B\pr\{X_B^*>t\}\le c A_{j,L}/t\qquad(t>0).
\end{equation}

For each ordered pair counted by $T_B$, the small tile of the first edge lies outside the nine-tile neighborhood of the second. Thus the probability that the first edge belongs to $I_B$ and the second to $K_B$ is $\rho=2^{-10}$. Conditional on $J$, the squared norm of the restriction of $T_B$ to this block has mean $\rho\|T_B\|_{\HS}^2$ and never exceeds $\|T_B\|_{\HS}^2$. With probability at least $\rho/2$ it is at least half this mean. Therefore
\[
 \pr\{X_B^*>t\}\le (2/\rho)
 \pr\{\|C_{I_B,K_B}\|_{\HS}>\sqrt{\rho/2}\,rt\}.
\]
Apply~\eqref{weak} at fixed marks and average. Use $|W_B|\le98r^2$ and at most $4V/r^2$ retained tiles to obtain~\eqref{tail}.

The remaining matrix $C_{W_B,W_B}-T_B$ has operator norm at most $c d^2\le cr$ by the absolute row sums, since $|C_{ef}|\le1$. Thus $\av{(W_j^*)^2}\le c+X_B^*$ for centers in $B$. Given $k\ge1$, put $t_j=(k A_{j,L})^2$ and take
\[
 Y_j=\ind_{\{X_B^*\le t_j\}} W_j^*
 \qquad(a\in B).
\]
By thermal Cauchy--Schwarz, the correlation discarded in~\eqref{obs} is bounded by
\[
 [|\av{G(W_j^*-Y_j)}|]\le
 c\,\frac{r^2}{V}\sum_B \E\left[\sqrt{X_B^*}\,\ind_{\{X_B^*>t_j\}}\right]
 \le c A_{j,L}/\sqrt{t_j}=c/k,
\]
using~\eqref{tail} at $t_j$ and integrating above it. No cutoff is differentiated.

For $i\le j$ the contribution of $T_B$ to $[|\av{Y_iY_j}|]$ is at most
\[
 c\sqrt{r_i/r}\,\frac{r^2}{V}\sum_B\E\left[X_B^*\ind_{\{X_B^*\le t_j\}}\right]
 \le c\sqrt{r_i/r}\,A_{j,L}(1+\log t_j).
\]
Here we kept the larger scale cutoff in~\eqref{rows}, dropped the smaller one and integrated~\eqref{tail} from 1 to $t_j$. The remaining matrix contributes at most $c\sqrt{r/r_i}$ by its operator norm. This is bounded by $c'\sqrt{r_i/r}$ for $j-i\le3$. For $j-i\ge4$ and $r\ge16$ it contributes zero, since the tail distance is at least $r-1-2r_i\ge 2d$.

This proves~\eqref{sum} with $\epsilon=c/k$ and $h_j=A_{j,L}\log(2+k A_{j,L})$, with constants independent of $k$. In~\eqref{end} take the volume limsup first, with $k,m$ fixed. The limiting upper bound uses $A_j$ in place of $A_{j,L}$ by monotonicity and continuity. For each fixed $k$ the sum of reciprocal weights diverges by~\eqref{div}. Send $m$ to infinity and then $k$ to infinity. The two examples in the statement follow by comparison with the divergent series $\sum_{j\ge2}1/(j\log j)$ or by summing over the bounded subsequence.
\hfill$\square$

\section{Proof of Theorem~\ref{pair}}

Take $Y_j=W_j^*$ with no truncation. Use the notation of~\eqref{m} for the small tiles of side $s=2^\ell$. For an ordered pair of these tiles let $x_{B,B'}=\|C_{I_B,I_{B'}}\|_{\HS}$. By~\eqref{strong},
\begin{equation}\label{blocks}
 \sum_{B,B'}\E x_{B,B'}^p \le c V s^{p-2} M_{\ell,L}^p
 \qquad(s\le L).
\end{equation}
Indeed each tile has at most a constant number of partners and $|I_B|\le2s^2$.

Fix $i\le j$ and put $r=r_j$. Split the entries of $C$ according to the distance between tails. Distances less than four give a matrix with bounded operator norm. Its contribution to $[|\av{Y_iY_j}|]$ is at most $c/\sqrt{r_i r}\le c\sqrt{r_i/r}$. For the other distances use bins $[4s,8s)$. The tile indices then differ in sup distance by at least 4 and at most 8. Only $\ell\le j$ can enter, as both tails are within $2r$ of $a$.

\subsection{Comparable radii}

Suppose $j-i\le2$. At a given center the absolute contribution from a bin is bounded by
\[
 \sum_{B,B'} x_{B,B'} w_{B,B'},\qquad
 w_{B,B'}=\|(z_i)_{I_B}\|_2\,\|(z_j)_{I_{B'}}\|_2.
\]
This follows by restricting each block to the bin before bounding its norm. A tile meets at most $c s$ distinct cuts about $a$, since the radii of its tails vary by at most $s-1$ and a tail on the $k$th cut has radius $k-1$ or $k$. Each cut of $z_i$ has squared mass at most $1/r_i^2$. Thus
\[
 \max w_{B,B'}\le c s/r^2,\qquad
 \sum_{B,B'} w_{B,B'}\le c/r,
\]
the latter by Cauchy--Schwarz and bounded partner count. For $q=p/(p-1)$ this gives $\|w\|_{\ell^q}\le c(s/r^2)^{1/p}r^{-1/q}$.

Only tiles $B$ within distance $2r$ of $a$ can give positive weight. Use H\"older's inequality on those pairs, then Jensen in the average over centers and disorder. Each such tile is eligible for at most $c r^2$ centers since $s\le r$. By~\eqref{blocks} the averaged contribution is at most
\begin{equation}\label{gain}
 c(s/r^2)^{1/p}r^{-1/q}
 \left(\frac{c r^2}{V}\sum_{B,B'}\E x_{B,B'}^p\right)^{1/p}
 \le c(s/r)^\theta M_{\ell,L}.
\end{equation}
The exponent $\theta$ is positive for every $p>1$.

\subsection{Separated radii}

Suppose $j-i\ge3$. Now the tail distance is at least $r-1-2r_i\ge r/2$, so a contributing bin has $r/16<s\le r$. For each large tile $A$ of side $r$, let $T_A$ consist of the entries in that bin on $W_A\times W_A$, with all other entries set to zero. Its norm is bounded by the sum of $x_{B,B'}$ over pairs with both tiles meeting the enlarged square of $A$. Each pair occurs for at most a constant number of $A$. Apply~\eqref{rows} and then H\"older's inequality and~\eqref{blocks}. The bin contributes at most
\[
 c\sqrt{r_i/r}\,\frac{r}{V}\sum_{B,B'}\E x_{B,B'}
 \le c\sqrt{r_i/r}\,(r/s)M_{\ell,L}
 \le c'\sqrt{r_i/r}\,(s/r)^\theta M_{\ell,L}.
\]
The two ratios are comparable here with an absolute constant.

Combining the bins, and absorbing a bounded factor in~\eqref{gain} when $j-i\le2$, gives~\eqref{sum} with $\epsilon=0$ and
\[
 h_j=1+\sum_{\ell=0}^j 2^{-\theta(j-\ell)}M_{\ell,L}.
\]
Take the volume limsup for fixed $m$ in~\eqref{end}, then let $m\to\infty$ using~\eqref{series}. Under the stated growth bound $H_j\le c(1+j)\log(2+j)$ by a geometric sum, which proves the last assertion.
\hfill$\square$

\end{document}